\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\EE}{\mathcal E}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\EF}{E_{\mathrm F}}
\newcommand{\EC}{E_{\mathrm C}}
\newcommand{\Diag}{\operatorname{diag}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\HS}[1]{\lVert #1\rVert_2}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\hypersetup{pdftitle={Entanglement cost of isotropic states and sharp qudit log-Sobolev inequalities},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Entanglement cost of isotropic states\\ and sharp qudit log-Sobolev inequalities\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 1.0, 12 December 2026
\end{center}
\noindent\textbf{Abstract.}
We prove that the entanglement cost of an isotropic state equals its entanglement of formation in every finite dimension. More generally, the formation cost of a state on any number of pairs is bounded below by the sum of the isotropic formation curves at the individual singlet fractions. The pairs may have different dimensions and arbitrary correlations. This determines the parallel and sequential entanglement costs of depolarizing channels and gives exact tensorization of the tracial $2$-log-Sobolev constant for qudits. The proof uses a determinant bound for block correlation matrices in terms of their block row squares. Integrating this bound requires different arguments on the two sides of a change of curvature. An equipartition of complex lines then controls the entropy of the block weights.

\section{A marginal bound for entanglement of formation}

Suppose Alice and Bob wish to prepare many copies of a noisy maximally entangled pair by local operations and classical communication. They may prepare a pure-state ensemble one copy at a time, but in general joint ensembles on many copies can be cheaper. For isotropic states we show that even the individual overlaps with maximally entangled vectors force the full one-copy rate.

All logarithms in the proofs are natural. Let $S(\rho)=-\tr\rho\log\rho$ and write $h(x)=-x\log x-(1-x)\log(1-x)$, with $0\log0=0$. We measure the convex roof $\EF$ of the pure-state marginal entropy in nats and divide by $\log 2$ to give operational costs in ebits. Put
\[
 \ket{\Phi_d}=d^{-1/2}\sum_{a=1}^d\ket{a}\ket{a},\qquad
 \Phi_d=\ket{\Phi_d}\bra{\Phi_d},\qquad
 \sigma_{d,F}=F\Phi_d+\frac{1-F}{d^2-1}(I-\Phi_d).
\]
Throughout, $d\ge2$ and $k=d-1$. The one-copy curve \cite{tv,fei} is specified by
\begin{align}
 \gamma_d(p)&=\frac{(\sqrt p+\sqrt{k(1-p)})^2}{d},\qquad
 p_*=\frac{4k}{d^2},\label{gamma}\\
 R_d(p)&=h(\gamma_d(p))+(1-\gamma_d(p))\log k
 \qquad(1/d\le p\le1),\notag\\
 f_d(p)&=\begin{cases}
  0&0\le p\le 1/d,\\
  R_d(p)&1/d\le p\le p_*,\\
  \log d-c_d(1-p)&p_*\le p\le1,
 \end{cases}
 \quad
 c_d=\begin{cases}2&d=2,\\
 \dfrac{d\log(d-1)}{d-2}&d>2.
 \end{cases}\label{curve}
\end{align}
In dimension two the last interval consists of one point.

\begin{theorem}\label{main}
Let $\rho$ be any state of $A_1\cdots A_n:B_1\cdots B_n$, with $\dim A_i=\dim B_i=d_i$. For arbitrary maximally entangled unit vectors $\phi_i$ on $A_iB_i$ set $F_i=\langle\phi_i,\rho_{A_iB_i}\phi_i\rangle$. Then
\begin{equation}\label{marg}
 \EF(\rho)\ \ge\ \sum_{i=1}^n f_{d_i}(F_i).
\end{equation}
The bound is attained for every prescribed list of fractions by a product of isotropic states in suitable local bases. In particular
\[
 \EF\left(\bigotimes_{i=1}^n\sigma_{d_i,F_i}\right)
       =\sum_{i=1}^n f_{d_i}(F_i).
\]
\end{theorem}

\begin{corollary}\label{cost}
With vanishing error under local operations and classical communication,
\begin{equation}\label{rate}
 \EC(\sigma_{d,F})=\frac{f_d(F)}{\log 2}.
\end{equation}
For the depolarizing channel $\mathcal D_{d,\lambda}(X)=(1-\lambda)X+\lambda(\tr X)I/d$, $0\le\lambda\le d^2/(d^2-1)$, both the parallel and the sequential entanglement costs equal \eqref{rate} at $F=1-\lambda+\lambda/d^2$.
\end{corollary}
\begin{proof}
The state cost is the regularized entanglement of formation \cite{hht}. The normalized Choi state of $\mathcal D_{d,\lambda}$ is $\sigma_{d,F}$ at the displayed fraction. Sending half a maximally entangled pair through the channel produces that state. Conversely, teleportation with this state simulates the channel, since the channel commutes with the unitary corrections. A joint approximation of the resource states works even for adaptive uses, by trace-distance contraction of the complete simulation. This is also the covariant case of Wilde's theorem \cite[Theorem~1 and Section~IV]{wilde}.
\end{proof}

\subsection{The entropy inequality}

Use the unnormalized Hilbert--Schmidt norm $\HS X^2=\tr X^*X$ and let $\tr_i$ be the ordinary partial trace over a tensor factor. The matrix form of the main assertion is
\begin{equation}\label{matrix}
 S(X^*X)\ \ge\ \sum_i f_{d_i}\left(\frac{\HS{\tr_i X}^2}{d_i}\right),
 \qquad \HS X=1,\qquad X\in\bigotimes_i M_{d_i}(\C).
\end{equation}
Indeed $X$ is the array of coefficients of a pure vector across the Alice--Bob cut. Contracting pair $i$ with $\bra{\Phi_{d_i}}$ gives the matrix $d_i^{-1/2}\tr_i X$. All the prescribed vectors can be put in this form at once by local changes of basis.

Let $\EE_i$ replace factor $i$ by $I_{d_i}/d_i$ after tracing it out. This is an orthogonal projection in Hilbert--Schmidt space. The supporting line in \eqref{curve} gives the following consequence.

\begin{corollary}\label{lsi}
For $D=\prod_i d_i$, all nonzero $X$ and all rates $t_i>0$,
\begin{equation}\label{lsiform}
 \sum_i t_i\HS{X-\EE_i X}^2
 \ \ge\ \min_i\frac{t_i}{c_{d_i}}\,
 \tr\left[X^*X\log\left(\frac{D X^*X}{\HS X^2}\right)\right].
\end{equation}
The constant is sharp, including on positive matrices. In this normalization the tracial $2$-log-Sobolev constant of a product of depolarizing generators is the minimum of the individual constants.
\end{corollary}
\begin{proof}
For $\HS X=1$ the fraction at site $i$ equals $\HS{\EE_i X}^2$. Subtract \eqref{matrix} from the dimension bound using $f_d(p)\ge\log d-c_d(1-p)$, and rescale. To see sharpness, vary only a minimizing site and use normalized identities elsewhere. In dimension $d>2$ take a positive diagonal matrix of Hilbert--Schmidt norm one with diagonal proportional to $(1,1/k,\ldots,1/k)$. Its fraction is $p_*$ and both bounds are equalities. For $d=2$ take the positive diagonal proportional to $(1,r)$ and let $r$ increase to one. The ratio of the entropy deficit to $1-p$ tends to two by \eqref{curve}.
\end{proof}

\subsection{Relation to earlier work}

Terhal and Vollbrecht \cite{tv} reduced the one-copy problem to a scalar convex hull. The curvature calculation in \cite{fei} completes the formula. Wilde \cite[Section~IV]{wilde} identified the cost problem for isotropic states in connection with channel simulation. The general cost question is also recorded in \cite{zoo}. Fang \cite[Theorems~7 and 8]{fang} obtained the qubit answer and a higher-dimensional bound from a cubic norm. Dong et al.\ \cite{twoqubit} study a stronger superadditivity statement for arbitrary states of a qubit pair. Wang \cite{wang} proved the two-factor isotropic formation formula in arbitrary dimensions, together with the sharp two-factor log-Sobolev inequality. Two factors allow the two complementary partial traces to be diagonalized in separate local bases. With three or more factors the complementary systems overlap.

Dong, Gao, Ou, Yao and Zhou \cite[Sections~1.1 and 1.4]{dong} obtain dimension-free approximate tensorization for a broader class of semigroups. The usual norm compression approach to exact tensorization runs into counterexamples for block matrices beyond two rows. Our proof addresses the tracial depolarizing generators. It does not require a norm compression inequality at real exponents near two.

\subsection{Outline of the argument}

For positive $X$ we measure one site of the coefficient matrix in a chosen basis. Write $X_{ij}$ for the resulting blocks and $b_{ij}=\HS{X_{ij}}^2$. The probabilities $b_{ij}$ sum to one. We prove that in a suitable basis the entropy lost on average is at least the isotropic formation curve at this site. The remaining fractions average exactly over the blocks, permitting induction.

The analytic step is a bound that holds in every basis with equal row masses. Its loss relative to the scalar curve is a classical binary entropy difference. To isolate just this difference we need a determinant inequality that groups all off-diagonal entries in a row before taking the trace. A commutator estimate accounts for noncommuting blocks. In the integral for entropy, the resulting scalar function changes curvature. We separate its convex continuation from a convex remainder and treat the latter by a tangent at a matrix depending on the scale. The choice of basis comes last. A topological equipartition and a prime interval theorem make a large majority of the diagonal block masses equal. The increase of the scalar formation curve pays for the possible variation of all the other masses.

\section{A determinant bound for block correlations}

For $0\le x<1$ put
\begin{equation}\label{phi}
 \ell(x)=\log(1+k\sqrt x)+k\log(1-\sqrt x),\qquad
 \ell'(x)=-\frac{dk}{2(1-\sqrt x)(1+k\sqrt x)} .
\end{equation}
Thus $\ell(r^2)$ is the log determinant of the $d$ by $d$ correlation matrix with all off-diagonal entries $r\ge0$. We use $\Pi$ for pinching onto the diagonal blocks. For the moment the block sizes may differ.

\begin{theorem}[Row determinant inequality]\label{det}
Let $I+A>0$, where $A=A^*$ has $d$ block rows and $\Pi A=0$. Put
\[
 S=\left(\frac{\Pi(A^2)}{k}\right)^{1/2}.
\]
Then $0\le S<I$ and
\begin{equation}\label{rowdet}
 \log\det(I+A)\le\frac1d\tr\ell(S^2).
\end{equation}
Equality holds for an equicorrelation matrix with nonnegative correlation, also after tensoring with an identity and conjugating by a block diagonal unitary.
\end{theorem}

Gao, Kirillova and Tong \cite{gao} give a determinant bound for scalar correlation matrices in terms of the root mean square of the off-diagonal entries. In \eqref{rowdet} the full spectrum of each row square enters. The change of curvature in \eqref{phi} makes the order of averaging and applying $\ell$ significant.

Each off-diagonal block of $A$ is a strict contraction by positivity on two blocks. Hence $S<I$. We shall also use
\begin{equation}\label{pinch}
 A^2\le k\Pi(A^2)=k^2 S^2,\qquad -kS\le A\le kS.
\end{equation}
In fact each component of $Av$ is a sum of $k$ vectors. Squaring the norm and using Cauchy--Schwarz gives the first assertion. Operator monotonicity of the square root gives the second.

\subsection{A trace inequality}

Set
\[
 g=((I-S)(I+kS))^{-1},\qquad H=(I+kS)^{-1}.
\]
Work in orthonormal bases of the individual blocks diagonalizing $S$. Use indices $a,b$ for the resulting scalar coordinates and put
\[
 s_a=S_{aa},\quad g_a=g_{aa},\quad H_a=H_{aa},\quad
 w_{ab}=|A_{ab}|^2,\quad \delta_a=\sum_b w_{ab}=k s_a^2 .
\]
In particular $w_{ab}=w_{ba}$ and $\Pi(A^2)$ is diagonal in these bases.

\begin{lemma}\label{trace}
With these conventions one has
\begin{equation}\label{trgoal}
 \sum_a g_a\left(\delta_a+(A^3)_{aa}
       -\frac12\sum_b w_{ab}(\delta_a+\delta_b)\right)\le\sum_a\delta_a .
\end{equation}
\end{lemma}

\begin{proof}
Write $B=kS-A$ and $C=S+A$. By \eqref{pinch} and $I+A>0$ we have
\[
 0\le B\le I+kS=H^{-1},\qquad C=dS-B .
\]
Expanding under the trace, using $A_{aa}=0$, gives
\begin{equation}\label{cbc}
 \tr gCBC=k\sum_{a,b}g_a w_{ab}s_b-k\sum_a g_a s_a^3-\tr g A^3 .
\end{equation}
Subtract the right side of \eqref{trgoal} from its left side and use \eqref{cbc}. Terms in which $s_b$ is replaced by $s_a$ cancel by
\[
 \delta_a+k s_a\delta_a-k s_a^3-\delta_a^2=\delta_a/g_a .
\]
The difference therefore equals
\begin{equation}\label{resid}
 k\sum_{a,b}g_a w_{ab}(s_b-s_a)\left(1-\frac{s_a+s_b}{2}\right)
       -\tr gCBC.
\end{equation}
Symmetrizing the sum replaces $g_a$ there by
\[
 \frac{g_a-g_b}{2}=\frac{g_a g_b}{2}(s_b-s_a)
          (k-1-k(s_a+s_b)).
\]
For $0\le x,y<1$,
\begin{equation}\label{commnum}
 k(k-1-k(x+y))\left(1-\frac{x+y}{2}\right)
      \le d^2(1-x)(1-y).
\end{equation}
If the left side is positive it is at most $k^2(1-x-y)$, which proves the bound. Thus the first term of \eqref{resid} is at most
\[
 \frac{d^2}{2}\sum_{a,b}H_aH_b w_{ab}(s_b-s_a)^2
 =\frac12\HS{H^{1/2}(BC-CB)H^{1/2}}^2 ,
\]
since $BC-CB=d(SA-AS)$.

We bound this commutator with the required factor of two. Put $Y=H^{1/2}BCH^{1/2}$. Then $\tr Y^2\ge0$. Indeed, cyclicity gives $\tr Y^2=\tr\big((BCH)^2\big)$. The identity $SH=(I-H)/k$ yields
\[
 BCH=\frac dk B-\left(\frac dk B+B^2\right)H .
\]
With $J=(d/k)B+B^2$, expansion and $BJ=JB$ give
\[
 \tr\big((BCH)^2\big)=
 \tr\left[\left(\frac dk B-J^{1/2}HJ^{1/2}\right)^2\right]\ge0 .
\]
This calculation also covers singular $B$. Since $BHB\le B$ and $H\le g$,
\[
 \tfrac12\HS{Y-Y^*}^2=\tr Y^*Y-\operatorname{Re}\tr Y^2
 \le\tr HCBHBC\le\tr HCBC\le\tr gCBC .
\]
The difference in \eqref{resid} is nonpositive.
\end{proof}

\subsection{The boundary and the stationary equation}

\begin{proof}[Proof of Theorem~\ref{det}]
Write $L(A)=d^{-1}\tr\ell(S^2)$. We first show that $L(A)\ge\log\det(I+A)-C_0$ with a constant depending only on the block sizes and $d$. For $0\le s<1$,
\[
 \ell(s^2)=k\log(1-s^2)+\log(1+ks)-k\log(1+s)
      \ge k\log(1-s^2)-k\log 2 .
\]
On block $i$, $I-S_i^2=k^{-1}\sum_{j\ne i}(I-A_{ij}A_{ji})$. Concavity of log determinant shows that
\[
 L(A)\ge\frac1d\sum_{i\ne j}\log\det(I-A_{ij}A_{ji})-C_0 .
\]
For fixed $i$, taking the Schur complement of the $i$th diagonal identity and bounding the determinant by the product of the diagonal block determinants gives
\[
 \log\det(I+A)\le\sum_{j\ne i}\log\det(I-A_{ji}A_{ij}).
\]
Average this over $i$ to obtain the claimed boundary estimate.

Fix $0<\theta<1$. The function $\log\det(I+A)-\theta L(A)$ tends to minus infinity at the singular boundary by that estimate. The closure of its domain is compact because the off-diagonal blocks are contractions. A maximum thus occurs in the interior. Write $M=(I+A)^{-1}$ at a maximum. Differentiating in all self-adjoint off-diagonal directions and using \eqref{phi}, we get
\begin{equation}\label{station}
 M=\Pi M-\frac{\theta}{2}(gA+Ag).
\end{equation}
Indeed, differentiation of $L$ in direction $V$ gives $-\tfrac12\tr g(AV+VA)$. The derivative extends continuously at zero eigenvalues of $S^2$.

The diagonal entries of $M(I+A)=I$ give
\[
 M_{aa}=1+\frac{\theta}{2}\sum_b(g_a+g_b)w_{ab}.
\]
Now multiply $M(I+A)=I$ on the right by $A$ and take traces. In $\tr (\Pi M) A^2$ one needs only $M_{aa}$ since $\Pi(A^2)$ is diagonal. Inserting \eqref{station} yields
\begin{align*}
 \sum_a\delta_a
 &=\theta\sum_a g_a\left(\delta_a+(A^3)_{aa}
         -\tfrac12\sum_b w_{ab}(\delta_a+\delta_b)\right)\\
 &\le \theta\sum_a\delta_a
\end{align*}
by Lemma~\ref{trace}. Therefore $A=0$ at a maximum, where the objective is zero. Let $\theta$ increase to one. The equality examples follow by diagonalizing the scalar equicorrelation matrix.
\end{proof}

\section{From determinants to entropy}

Let $X>0$ on $\C^d\otimes\C^m$, $\HS X=1$. In a basis on the first factor write $D_i=X_{ii}$, $D=\Diag(D_i)$ and $O=X-D$. Assume that each block row has squared norm $1/d$. Use the notation
\begin{equation}\label{mass}
 b_{ij}=\HS{X_{ij}}^2,\quad
 a_i=b_{ii},\quad q_i=\sum_{j\ne i} b_{ij}=1/d-a_i,\quad
 p=\sum_i a_i,\quad q=\sum_i q_i=1-p .
\end{equation}
Terms involving a normalized zero block are omitted. For $a_i>0$ one has $0<d a_i\le1$. The conclusion will also hold for positive semidefinite matrices.

\begin{proposition}\label{entropy}
In a basis with the row masses in \eqref{mass}, if $p\ge1/d$ and $d\ge3$ then
\begin{equation}\label{entineq}
 S(X^2)-\sum_{i,j} b_{ij} S(X_{ij}^*X_{ij}/b_{ij})
 \ \ge\ R_d(p)-\left[h(p)-\frac1d\sum_i h(d a_i)\right].
\end{equation}
It holds also for $d=2$ when $a_1=a_2$.
\end{proposition}

We first prove the estimate for $X>0$ and $1/d<p<1$. For $t>0$ define
\begin{equation}\label{at}
 A(t)=(tI+D)^{-1/2}O(tI+D)^{-1/2},\qquad
 W(t)=\Pi(A(t)^2)/k .
\end{equation}
Theorem~\ref{det} gives
\begin{equation}\label{integrand}
 \log\det(tI+X)-\log\det(tI+D)\le \frac1d\tr\ell(W(t)).
\end{equation}
For comparison use the scalar $d$ by $d$ matrix $X_0$ with diagonal $\alpha=\sqrt{p/d}$ and every off-diagonal entry $\beta=\sqrt{q/(dk)}$. Thus
\[
 c=\frac{\alpha}{\beta}=\sqrt{\frac{kp}{q}}>1,\qquad
 w_0(t)=\frac{\beta^2}{(t+\alpha)^2}.
\]
The left side of \eqref{integrand} for $X_0$ is exactly $\ell(w_0(t))$. The eigenvalues of $X_0$ are $\alpha+k\beta$ and $k$ copies of $\alpha-\beta$, so $S(X_0^2)=R_d(p)$.

\subsection{Splitting at the change of curvature}

For $k\ge2$ let
\[
 r_0=\frac{k-1}{2k},\qquad b=\frac1{r_0}=\frac{2k}{k-1}.
\]
Let $\ell_0$ agree with $\ell$ on $[0,r_0^2]$ and continue by its tangent line to infinity. Put $\phi=\ell_0-\ell$ on $[0,1)$. From \eqref{phi}, $\ell_0$ is decreasing and convex, and $\phi$ is nonnegative, increasing and convex. The function $u\mapsto\ell_0(e^u)$ is decreasing and concave, as $x/((1-\sqrt x)(1+k\sqrt x))$ is increasing on $(0,1)$. For $d=2$ we will use $\ell_0=\ell$ on $[0,1)$ and $\phi=0$. The logarithmic concavity assertion in the form $u\mapsto\ell_0(e^u)$ still holds on its domain. The use of ordinary convexity below will be unnecessary in that case.

\begin{lemma}\label{convex}
For the upper part $\ell_0$ one has
\begin{align}
 &\limsup_{T\to\infty}4\int_0^T t
   \left[\frac1d\tr\ell_0(W(t))-\ell_0(w_0(t))\right]\dd t
   \notag\\[-2pt]
 &\hspace{13mm}\le
 \sum_{i\ne j} \tr\left[|X_{ij}|^2\log\frac{|X_{ij}|^2}{b_{ij}}\right]
        +\sum_i q_i\log\frac{d q_i}{q} .\label{cvgoal}
\end{align}
Here $|Y|=(Y^*Y)^{1/2}$.
\end{lemma}

\begin{proof}
For a directed pair with $b_{ij}>0$ set $\lambda_{ij}=b_{ij}/q_i$. In each nonzero off-diagonal row these numbers sum to one. Trace convexity gives
\begin{equation}\label{jensrow}
 \tr\ell_0(W(t))\le\sum_{i\ne j}\lambda_{ij}
 \tr\ell_0\left(\frac{A_{ij}(t)A_{ij}(t)^*}{k\lambda_{ij}}\right).
\end{equation}
A row with $q_i=0$ contributes zero. For $d=2$ each nonzero row has a single term, so we use equality. Trace convexity follows by diagonalizing the average, applying scalar Jensen to each diagonal entry in this basis, and then using spectral decompositions of the summands.

For each directed pair fix a singular value decomposition of $X_{ij}$, with positive singular values $s_l$ and corresponding left and right vectors $u_l,v_l$. Set
\[
 B_l=\frac{s_l}{\sqrt{k\lambda_{ij}}},\qquad
 C_l=\frac{\langle u_l,D_i u_l\rangle+\langle v_l,D_j v_l\rangle}{2}.
\]
These quantities depend on $(i,j)$. We claim that
\begin{equation}\label{prodtransfer}
 \tr\ell_0\left(\frac{A_{ij}(t)A_{ij}(t)^*}{k\lambda_{ij}}\right)
 \le \sum_l \ell_0\left(\frac{B_l^2}{(t+C_l)^2}\right).
\end{equation}
To see this, take any subset $J$ of $r$ singular vectors and form the matrices $U,V$ with the chosen columns. The product of the top $r$ singular values of $A_{ij}(t)$ bounds the absolute determinant of its compression between any two orthonormal $r$-frames, by the norm of its $r$th exterior power. Orthonormalize the columns of $(tI+D_i)^{1/2}U$ and $(tI+D_j)^{1/2}V$ using their Gram matrices. The resulting determinant in absolute value is
\[
 \frac{\prod_{l\in J}s_l}{
 \sqrt{\det(U^*(tI+D_i)U)\det(V^*(tI+D_j)V)}}
 \ \ge\ \prod_{l\in J}\frac{s_l}{t+C_l}
\]
by Hadamard's inequality and the arithmetic-geometric mean inequality. Thus the logarithms of the positive squared singular values on the left of \eqref{prodtransfer}, including the scale factor, have at least as large a sum of their $r$ largest entries as the logarithms on the right, for every $r$. Both lists have the same length because the multipliers are invertible. Applying the increasing convex function $u\mapsto-\ell_0(e^u)$ gives \eqref{prodtransfer}. For clarity, partial-sum inequalities imply the same comparison of sums of $(u-a)_+$ for every $a$ by maximizing over $r$. Increasing convex piecewise linear approximation on the finite range gives the stated rule. Zero singular values contribute zero.

Summing over all directed pairs and their singular vectors, we have
\begin{equation}\label{budgets}
 \sum_{i\ne j,l}\lambda_{ij}B_l^2=q/k,\qquad
 \sum_{i\ne j,l}\lambda_{ij} C_l^2\le p .
\end{equation}
For the second inequality use
$\sum_l C_l^2\le(a_i+a_j)/2$ by Cauchy--Schwarz. The row sum with $a_i$ is at most $p$. For the other sum, symmetry $b_{ij}=b_{ji}$ gives
\[
 \sum_{i\ne j}\lambda_{ij}a_j
 =\sum_{i:q_i>0}\frac1d
 -\sum_{\substack{i<j\\b_{ij}>0}} b_{ij}
       \left(\frac{q_j}{q_i}+\frac{q_i}{q_j}\right)
 \le 1-q=p .
\]
Using both orientations is essential here.

For fixed $u>0$, the function
\[
 z\longmapsto\ell_0\left((u+\sqrt z)^{-2}\right)
\]
is increasing and concave for $z\ge0$ when $d\ge3$. Indeed, the derivative of $y\mapsto\ell_0(y^{-2})$ on $y\ge b$ is $dk/[y(y-1)(y+k)]$. Below $b$ it is a positive constant times $y^{-3}$, matching continuously and decreasing throughout. For $d=2$ use the same derivative on $y>1$ and $z\ge1$. In this case $B_l=s_l\le C_l$ follows from positivity on the two scalar vectors $u_l,v_l$.

In the integral of each term in \eqref{prodtransfer} substitute $t=B_l u$. First truncate all the new integrals at the common upper limit $T/\beta$. At each $u$, Jensen's inequality with weights proportional to $\lambda_{ij}B_l^2$, applied at $z=C_l^2/B_l^2$, and \eqref{budgets} give
\[
 \frac1d\sum_{i\ne j,l}\lambda_{ij}B_l^2
       \ell_0((u+C_l/B_l)^{-2})
 \le \beta^2\ell_0((u+c)^{-2}).
\]
Multiplication by $u$ and integration give exactly the scalar comparison on the right.

The true upper limit is $T/B_l$. Since
\[
 u\ell_0((u+C_l/B_l)^{-2})=-\frac{dk}{2u}+O(u^{-2})
 \quad(u\to\infty),
\]
the correction after including $4/d$ converges to
\[
 k\sum_{i\ne j,l}\lambda_{ij}B_l^2
        \log\frac{B_l^2}{\beta^2}
 =\sum_{i\ne j,l}s_l^2\log\frac{s_l^2}{b_{ij}}
    +\sum_i q_i\log\frac{d q_i}{q}.
\]
This proves \eqref{cvgoal}.
\end{proof}

\subsection{Recovering the convex remainder}

The linear continuation alone discards part of the bound when $p<p_*$. We now recover it. Recall that $b=2k/(k-1)$, so $b\le4$.

\begin{lemma}\label{resol}
For $k\ge2$, $c>1$ and every $z>0$, put $L(u)=\phi'(1/[c^2(1+u)^2])$. Then
\begin{equation}\label{resint}
 \int_0^\infty \frac{u L(u)}{1+u}
 \left(\frac1{u+z}+\frac1{u+1/z}-\frac2{u+1}\right)\dd u\ \ge0.
\end{equation}
\end{lemma}
\begin{proof}
The assertion is immediate at $z=1$. Otherwise put $\eta=z+1/z-2>0$. The integrand in \eqref{resint} equals
\[
 \eta\, L(u)\,m(u)\,\frac{u(1-u)}{(1+u)^4},
 \qquad m(u)=\frac{1}{1+\eta u/(1+u)^2}.
\]
Here $L$ decreases weakly and vanishes for $u\ge b/c-1$, in particular for $u\ge3$. If $L(1)=0$ the integrand is nonnegative. Suppose $L(1)>0$, so $b>2c$. For $1<y<b$ we have
\begin{equation}\label{phider}
 \phi'(y^{-2})=\frac{dk}{2}\left(
 \frac{y^2}{(y-1)(y+k)}-\frac{b^2}{(b-1)(b+k)}
 \right)=C_k\frac{(b-y)^2}{(y-1)(y+k)}
\end{equation}
with $C_k>0$, by expanding the numerator. Since $b\le4$ and $c>1$,
\[
 L(1)\le \left(\frac{b-2c}{b-3c/2}\right)^2 L(1/2)
          \le \frac{16}{25} L(1/2).
\]
For all $u\ge0$ we have $m(u)\ge m(1)$, and for $1\le u\le3$ we have $m(u)\le(4/3)m(1)$. Write $J(v)=\int_0^v u(1-u)/(1+u)^4\dd u$. Direct integration gives
\[
 J(v)=\frac{v^2(3-v)}{6(1+v)^3},\quad
 J(1/2)=5/162,\quad J(1)=1/24,\quad J(3)=0 .
\]
Use the lower bounds on the positive part and the upper bounds on the absolute value of the negative part. After division by $\eta m(1)L(1)$ the integral is at least
\[
 J(1)+\frac9{16}J(1/2)-\frac43 J(1)>0 .
\]
\end{proof}

\begin{lemma}\label{remainder}
For $d\ge3$ and $c>1$,
\begin{equation}\label{remainderineq}
 \frac1d\int_0^\infty t\tr\phi(W(t))\dd t
      \ge \int_0^\infty t\,\phi(w_0(t))\dd t .
\end{equation}
\end{lemma}
\begin{proof}
Diagonalize the individual $D_i$ and call the resulting positive eigenvalues $x_a$, with a single index over all blocks. Set
\[
 u_a(t)=\frac1{c^2}\left(\frac{x_a}{t+x_a}\right)^2,\qquad
 \lambda_a(t)=\phi'(u_a(t)).
\]
By scalar convexity on each spectral measure followed by the tangent bound at $u_a(t)$,
\begin{equation}\label{tang}
 \tr\phi(W(t))\ge
 \sum_a\big[\phi(u_a(t))-u_a(t)\lambda_a(t)\big]
 +\frac1k\sum_{a,j}
 \frac{|O_{aj}|^2\lambda_a(t)}{(t+x_a)(t+x_j)} .
\end{equation}
Here $a,j$ index scalar coordinates. All integrals with weight $t$ converge, since the terms vanish for large $t$ and $I+A(0)>0$.

After the substitution $t=x_a u$, the integrated first sum equals
\[
 p\int_0^\infty u\big[\phi(v(u))-v(u)L(u)\big]\dd u,\qquad
 v(u)=1/[c^2(1+u)^2],
\]
where $L=\phi'\circ v$. For a pair of reversed terms in the second sum, substitute $t=x_a u$ in the first term and $t=x_j u$ in the second. With $z=x_j/x_a$, the two kernels become $u/[(1+u)(u+z)]$ and $u/[(1+u)(u+1/z)]$. The coefficients $|O_{aj}|^2$ agree in the two directions. Lemma~\ref{resol} therefore bounds the integrated second sum from below by
\[
 \frac qk\int_0^\infty \frac{u L(u)}{(1+u)^2}\dd u
       =p\int_0^\infty u v(u)L(u)\dd u .
\]
The tangent terms cancel. Dividing by $d$ and using $t=\alpha u$ gives \eqref{remainderineq}.
\end{proof}

\subsection{The entropy balance}

\begin{proof}[Proof of Proposition~\ref{entropy}]
For $x\ge0$ and $T\to\infty$,
\begin{equation}\label{logint}
 4\int_0^T t\log(1+x/t)\dd t
 =4Tx-2x^2\log T+x^2\log x^2-x^2+o(1).
\end{equation}
For example the derivative of the unscaled integral in $x$ is $T-x\log((T+x)/x)$. Apply \eqref{logint} to the difference for $X,D$ and subtract the difference for $X_0,\alpha I_d$. The terms in $T$ cancel by equality of traces in each pair, and the terms involving the difference of squared norms cancel because that difference is $q$ in both pairs.

Combine \eqref{integrand}, $\ell=\ell_0-\phi$, Lemma~\ref{convex} and Lemma~\ref{remainder}. For $d=2$ the remainder is zero. With $J(Y)=\tr |Y|^2\log |Y|^2$ we get
\begin{align*}
 J(X)-J(D)-J(X_0)+p\log(p/d)
 &\le \sum_{i\ne j}\big(J(X_{ij})-b_{ij}\log b_{ij}\big)\\
 &\qquad +\sum_i q_i\log(d q_i/q).
\end{align*}
Since $J(D)=\sum_i J(D_i)$ and $-J(X_0)=R_d(p)$, changing signs and normalizing the blocks gives the lower bound
\[
 R_d(p)-\sum_i a_i\log(d a_i/p)-\sum_i q_i\log(d q_i/q).
\]
The two sums together equal $h(p)-d^{-1}\sum_i h(d a_i)$ by $a_i+q_i=1/d$, as asserted.

If $q=0$, $X$ is block diagonal and the left side of \eqref{entineq} equals $\log d$, so equality holds. For all remaining boundary cases work directly with $X\ge0$. For $t>0$ all the matrices $tI+D$ and $tI+X$ are invertible. The comparison \eqref{prodtransfer} and the two budgets are unchanged. At $p=1/d$ allow $c=1$. The integrals near $t=0$ in \eqref{logint} remain finite. In \eqref{tang} omit the coordinates with $x_a=0$, since their entire rows vanish by positivity. For $c=1$ the logarithmic singularity of $\phi(v(u))$ at zero and the $O(1/u)$ singularity of $L(u)$ are integrable with the indicated weight $u$. The proof of Lemma~\ref{resol} applies verbatim with $c=1$. In \eqref{jensrow} a row term involving $\ell_0$ is bounded near zero for $d\ge3$, since the linear continuation is evaluated on bounded matrices. For $d=2$, the expression $\ell_0((u+C_l/B_l)^{-2})$ is at worst logarithmic at zero. These observations prove \eqref{entineq} directly including the boundary.
\end{proof}

\section{Choosing the basis}

For a unit vector $v\in\C^d$ let $X_{vv}=(\bra v\otimes I)X(\ket v\otimes I)$. We will apply an equipartition to the two continuous functions of a complex line
\begin{equation}\label{twofunc}
 \C v\longmapsto \tr (X^2)_{vv},\qquad
 \C v\longmapsto d\,\tr X_{vv}^2 .
\end{equation}
The first function sums to one on the lines of any orthonormal basis. For the second, the average on a basis is $p$ in \eqref{mass} and may depend on the basis.

\subsection{Equalizing two functions on complex lines}

\begin{lemma}\label{top}
If $m$ is a prime power and $f$ is a continuous complex-valued function on the lines of $\C^m$, some orthogonal decomposition into lines has $f$ constant on all its members.
\end{lemma}
\begin{proof}
The goal is to make the two real components constant in the same basis. We give the prime-power step explicitly. Fix a prime $l$ and use cohomology with coefficients in $\mathbb F_l$. Write $\widehat B$ for the manifold of ordered orthogonal decompositions of $\C^l$ into lines and $B=\widehat B/C_l$ for the quotient under cyclic permutation. Over $B$ the complex bundle of functions on these $l$ lines with sum zero has nonzero top Chern class $e$.

For odd $l$ this is the line case of the index theorem of Basu and Kundu \cite[Theorem~A]{bk}. In detail, if $v$ is the degree-two generator of the polynomial part of $H^*(BC_l)$ and $u$ is the degree-one generator, the kernel of the classifying map in cohomology for this free action is $(uv^{l-1},v^l)$. The reduced complex permutation representation is the sum of the characters of weights $1,\ldots,l-1$, with top Chern class $(l-1)!\,v^{l-1}$ before pullback. Its image is nonzero. For $l=2$ the ordered space is the sphere of complex lines in $\C^2$ and taking the orthogonal line acts antipodally. On $B=\R P^2$ the underlying real bundle is the sum of two sign lines. Its mod-two Euler class is the square of the degree-one generator, which is nonzero.

For $r\ge1$ build a parameter space $Y_r$ of decompositions of $(\C^l)^{\otimes r}$ into lines. Let $Y_1=B$ and set
\[
 Y_r=\widehat B\times_{C_l}(Y_{r-1})^l .
\]
The cyclic group rotates the factors together with the top lines. Take each top line tensored with the lines of the decomposition chosen for its factor. This defines $l^r$ mutually orthogonal lines, as a locally labeled family. Denote the bundle of complex functions on them with sum zero by $V_r$ and its top Chern class by $e_r$. These spaces are closed connected manifolds of even real dimension. For odd $l$ they are orientable, since the deck transformations of odd order preserve orientation and the factors have even dimension. For $l=2$ mod-two integration suffices.

Suppose $e_{r-1}\ne0$. The projection $\pi:Y_r\to B$ splits the reduced function bundle into the pullback of the top reduced bundle, using the means on the $l$ groups of lines, and a bundle $U$ of within-group zero-sum functions. Thus
\[
 e_r=\pi^*e\smile c_{\mathrm{top}}(U),\qquad
 c_{\mathrm{top}}(U)|_{\text{fiber}}=e_{r-1}^{\boxtimes l}.
\]
Choose a complementary class $a$ on $Y_{r-1}$ with $\int_{Y_{r-1}} e_{r-1}\smile a=1$ by Poincaré duality. Its degree is even. The external product $a^{\boxtimes l}$ extends to a class $\widetilde a$ on $Y_r$. To check this at the cochain level, lift a finite cell structure from $B$ to $\widehat B$ and use identical cell structures on the remaining factors. Take the external product of the constant zero-degree cocycle on $\widehat B$ with $l$ copies of the same cellular cocycle for $a$. The product is invariant as the degree is even. It descends to the quotient cellular cochains, since the action on the base cells is free and the quotient cells have lifts with the same cellular boundary incidences counted over each orbit. This uses no division by $l$.

Fiber integration of $c_{\mathrm{top}}(U)\smile\widetilde a$ is therefore the constant one, by restriction to a fiber. The projection formula gives
\[
 \pi_!(e_r\smile\widetilde a)=e\ne0 .
\]
This proves the induction. The values of $f$ on the lines minus their mean give a section of $V_r$. A nowhere-zero section would split off a trivial complex line, making the top Chern class zero. A zero gives the required basis.
\end{proof}

\subsection{A family of equal diagonal masses}

\begin{lemma}\label{choose}
Let $X\ge0$, $\HS X=1$ and put $F=\HS{\tr_1 X}^2/d$, where $\tr_1$ traces the first, $d$-dimensional, factor. There is an orthonormal basis of the first factor with row masses $1/d$. With $x_i=d a_i$ and $p=d^{-1}\sum_i x_i$ in this basis, one has $p\ge F$. For $2\le d\le5$ all $x_i$ can be equal. For $d\ge6$ one can arrange that for some $t\ge0$,
\begin{equation}\label{majority}
 |x_i-F|\le t\ \text{ for all }i,\qquad
 x_i=F+t\ \text{ for at least }5d/6\text{ indices}.
\end{equation}
\end{lemma}
\begin{proof}
In any basis,
\[
 F=\frac1d\HS{\sum_i D_i}^2\le\sum_i\HS{D_i}^2=p .
\]
If $d$ is a prime power, apply Lemma~\ref{top} with the two functions in \eqref{twofunc} as the real and imaginary parts. The common row mass is $1/d$.

In all remaining dimensions $d\ge6$ choose a prime power $m$ with $5d/6\le m\le d$. For $d\ge30$ apply Nagura's theorem \cite{nagura} at $\lfloor5d/6\rfloor\ge25$, using a prime strictly larger than that integer and smaller than six fifths of it. For $6\le d<30$ one may take the largest member of
\[
 \{5,7,8,9,11,13,16,17,19,23,25,29\}
\]
not exceeding $d$.

Among bases with equal row masses, minimize $\sum_i|x_i-F|$. Such bases exist by taking a Fourier basis relative to an eigenbasis of the partial trace of $X^2$ over the second factor. The constraint is closed on the compact unitary group. Order the minimizing basis by decreasing $|x_i-F|$. In the span of the first $m$ vectors apply Lemma~\ref{top} to the restrictions of \eqref{twofunc}. The common row mass stays $1/d$, since its sum on this subspace is unchanged. Let the common new $x_i$ be $y$. Minimality before the replacement gives
\[
 |y-F|\ge\frac1m\sum_{i=1}^m|x_i-F|\ge
       \max_{i>m}|x_i-F|,
\]
where the $x_i$ on the right refer to the old basis and the empty maximum is zero. If $y<F$, the sum of the new deviations from $F$ would be at most $-(2m-d)|y-F|<0$. This contradicts $p\ge F$ for the new basis. Taking $t=y-F$ proves \eqref{majority}. In the prime-power case we use $t=p-F$ in the original equalized basis.
\end{proof}

\section{The scalar entropy estimate}

We include the necessary calculus for the one-copy curve. On $1/d<p<1$ parametrize
\begin{equation}\label{param}
 p=\frac{(1+kr)^2}{d(1+kr^2)},\qquad
 \gamma_d(p)=\frac{1}{1+kr^2},\qquad 0<r<1 .
\end{equation}
With $G=(1-r)(1+kr)$ and $U=1+kr^2$,
\begin{equation}\label{calc}
 \frac{dp}{dr}=\frac{2kG}{dU^2},\qquad
 R_d'(p)=\frac{2dr\log(1/r)}G,\qquad
 R_d''(p)=\frac{d^2}{k}\left(\frac UG\right)^3
     \left(\log(1/r)-\frac GU\right).
\end{equation}
The derivative of the last parenthesis in $r$ is $-(1-kr^2)G/(rU^2)$. For $k>1$ the parenthesis is positive at $1/k$ by $\log k>2(k-1)/(k+1)$, negative just below one, and vanishes at one. Thus after $r=1/k$ there is one change from convexity to concavity. At $r=1/k$ we have $p=p_*$, value $\log d-c_d(1-p_*)$ and slope $c_d$. The difference from this tangent first increases and then is concave up to the endpoint, where it is zero. For $k=1$ the parenthesis decreases to zero and the limiting slope is two. These facts and the zero right derivative at $1/d$ prove
\begin{equation}\label{scalarfacts}
 f_d\text{ is convex and nondecreasing},\qquad
 f_d\le R_d\ \text{on }[1/d,1],\qquad f_d(p)\ge\log d-c_d(1-p).
\end{equation}

\subsection{An explicit slope bound}

\begin{lemma}\label{slope}
For $d\ge6$, $a=1/d$ and $a<x<1$,
\begin{equation}\label{slopeeq}
 f_d'(x)\ge\frac{17}{5}\min\left\{1-\frac ax,\frac7{10}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
On the curved part take $x=p$ in \eqref{param} and set $v=kr$, so $0<v\le1$. Equation \eqref{calc} gives
\[
 \frac{R_d'(x)}{1-a/x}
 =\frac{2(k+1)(1+v)\log(k/v)}
        {(k-v)(2+(1-1/k)v)} .
\]
Use $-\log v\ge2(1-v)/(1+v)$ and $v^2\ge2v-1$. It suffices to prove
\[
 2(k+1)\big[(1+v)\log k+2(1-v)\big]\ge
 \frac{17}{5}\left[2k+(k-3)v-(1-1/k)(2v-1)\right].
\]
Both sides are affine in $v$. At zero the inequality follows from $\log k\ge\log 5>8/5$. At one it becomes
\[
 \log k\ge\frac{17}{20}\left(3+\frac1k-\frac8{k+1}\right).
\]
This holds at $k=5$ and the left side minus the right side has derivative
$1/k+17/(20k^2)-34/[5(k+1)^2]>0$ for $k\ge5$, since $(k+1)^2/k\ge36/5$. This proves the curved part. The slope on the linear part is at least $17\cdot7/50$ by the same estimate at the joining point, where $1-a/p_*=1-d/(4k)\ge7/10$.
\end{proof}

\begin{lemma}\label{pay}
For $d\ge6$, $1/d\le F<p<1$ and $\Delta=p-F$,
\begin{equation}\label{payineq}
 f_d(p)-f_d(F)\ge
 \min\left\{\frac{5\Delta^2}{4p(1-p)},\,3h(1/6)\Delta\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Let $a=1/d$, $z_*=8/13$ and $p_0=a/(1-z_*)=13a/5<1/2$. For $0<z\le z_*$ put $p'=a/(1-z)$. Over $[a,p']$ the minimum in \eqref{slopeeq} is $1-a/x$. Integration shows that the average slope on this interval is at least
\[
 \frac{17}{5}\frac{z+(1-z)\log(1-z)}{z}
 \ge \frac{17}{5}z P(z),\qquad
 P(z)=\sum_{j=0}^4\frac{z^j}{(j+1)(j+2)} .
\]
The last inequality is truncation of a positive series. We use two elementary estimates,
\begin{align}
 \frac{17}{5}z_*P(z_*)&>\frac{34}{25}>3h(1/6),\label{num1}\\
 \frac{17}{5}P(z)\left(1-\frac{1}{6(1-z)}\right)&\ge\frac54
                 \qquad(0\le z\le z_*).\label{num2}
\end{align}
For \eqref{num1} substitute $8/13$ and use $3h(1/6)=\tfrac12\log(6^6/5^5)$, with $\exp(68/25)>6^6/5^5$ already from the Taylor sum through degree eight. For \eqref{num2} multiply by $6(1-z)$. The polynomial
$(17/5)(5-6z)P(z)-(15/2)(1-z)$ has negative coefficients at all degrees from two through five and is positive at zero and $8/13$. Concavity gives the result.

If $p\ge p_0$, the average slope on $[F,p]$ is at least that on $[a,p_0]$ by convexity. Use \eqref{num1}. If $p<p_0$, shift the interval $[F,p]$ to $[a,a+\Delta]$, which can only decrease its average slope. Set $p'=a+\Delta$ and $z=\Delta/p'$. Then $1-p'\ge1-1/[6(1-z)]$, so \eqref{num2} yields an average slope at least $5\Delta/[4p'(1-p')]$. This is at least $5\Delta/[4p(1-p)]$, since $p'\le p<1/2$.
\end{proof}

\subsection{The entropy of the two outcomes}

\begin{lemma}\label{pay2}
Suppose $d\ge6$, $x_i\in[0,1]$ satisfy \eqref{majority}, $p=d^{-1}\sum_i x_i$ and $1/d\le F\le p$. Then
\[
 h(p)-\frac1d\sum_i h(x_i)\le f_d(p)-f_d(F).
\]
\end{lemma}
\begin{proof}
The cases $t=0$ and $p=1$ are immediate. Otherwise put $y=F+t$ and $L=\min(2t,y)$. The $x_i$ lie in $[y-L,y]$, and at most $d/6$ differ from $y$. Since $t>0$ and $F>0$, $L>0$. Hence
\[
 \rho=\frac{y-p}{L}\le\frac16,\quad
 \Delta=p-F=t-\rho L\ge(1-2\rho)t>0 .
\]
For an index $I$ uniform on $\{1,\ldots,d\}$, the variance of $x_I$ is at most $\rho(1-\rho)L^2$, by expanding $\mathbb E[(y-x_I)(x_I-y+L)]\ge0$. The entropy difference is the mean relative entropy of a Bernoulli variable of parameter $x_I$ from one of parameter $p$. Using $\log u\le u-1$ gives the bound
\[
 \frac{\operatorname{Var}(x_I)}{p(1-p)}
 \le\frac{4\rho(1-\rho)}{(1-2\rho)^2}\frac{\Delta^2}{p(1-p)}
 \le\frac{5\Delta^2}{4p(1-p)} .
\]

For a second bound, replace each $x_i$ by a random endpoint of $[y-L,y]$ with that mean. Concavity of $h$ can only increase the entropy difference. Now the lower endpoint has probability $\rho$. The difference is mutual information between the endpoint label and a bit whose conditional success probability is the value at the chosen endpoint. Generate this bit by reporting the endpoint label, with orientation chosen so that the upper endpoint gives one, with probability $L$. Otherwise report an independent bit of parameter $(y-L)/(1-L)$. When $L=1$ only the first rule is used. Even revealing which rule was used gives mutual information just $Lh(\rho)$. Thus the difference is at most
\[
 Lh(\rho)\le 2t h(1/6)\le3\Delta h(1/6).
\]
Lemma~\ref{pay} finishes the proof.
\end{proof}

\section{Iteration over the pairs}

We first combine the two estimates for one site. For a nonzero matrix $Y$ write $\mathcal S(Y)=S(Y^*Y/\HS Y^2)$.

\begin{lemma}\label{meas}
If $X\ge0$, $\HS X=1$ on $\C^d\otimes\C^m$, there is a basis on the first factor such that
\begin{equation}\label{measbound}
 \mathcal S(X)\ge f_d\left(\HS{\tr_1 X}^2/d\right)
                 +\sum_{i,j} b_{ij}\mathcal S(X_{ij}).
\end{equation}
\end{lemma}
\begin{proof}
Take the basis of Lemma~\ref{choose} and write $F=\HS{\tr_1 X}^2/d$. When $F\ge1/d$ combine Proposition~\ref{entropy} with $R_d(p)\ge f_d(p)$ and Lemma~\ref{pay2}. In dimensions two through five the binary entropy difference vanishes and monotonicity suffices.

If $F<1/d$, the first term vanishes and any basis works. To see this, write $X$ as a column of block rows $Y_i$. Then $X^*X=\sum_i Y_i^*Y_i$, and concavity of entropy bounds its entropy from below by the weighted entropies of the normalized $Y_i^*Y_i$. Their nonzero eigenvalues agree with those of the normalized $Y_iY_i^*$. Apply concavity to $Y_iY_i^*=\sum_j X_{ij}X_{ij}^*$ to obtain the desired sum.
\end{proof}

\begin{proof}[Proof of \eqref{matrix}]
Proceed by induction, the empty product being scalar. First take $X\ge0$ and use \eqref{measbound} at the first site. The induction hypothesis for arbitrary matrices on the remaining sites applies to each nonzero $X_{ij}/\sqrt{b_{ij}}$. For each remaining site $l$ the partial trace is taken blockwise, so
\[
 \sum_{i,j:b_{ij}>0} b_{ij}
 \frac{\HS{\tr_l(X_{ij}/\sqrt{b_{ij}})}^2}{d_l}
 =\frac{\HS{\tr_l X}^2}{d_l} .
\]
Here the index $l$ retains its original label within each block. Convexity of each $f_{d_l}$ proves the induction step for positive $X$. The basis change was unitary conjugation on the first factor, leaving all these fractions unchanged.

For arbitrary $X$ let $P=(XX^*)^{1/2}$ and $Q=(X^*X)^{1/2}$. The block matrix with diagonal $P,Q$ and upper-right entry $X$ is positive by polar decomposition. Taking the partial trace at site $i$ preserves positivity. Consequently
\[
 \tr_i X=(\tr_i P)^{1/2}K_i(\tr_i Q)^{1/2}
\]
for a contraction $K_i$. This factorization follows from the Schur complement with a small positive identity added to both diagonal blocks, followed by a compactness limit. Hilbert--Schmidt Cauchy--Schwarz applied to $\tr_i P$ and $K_i(\tr_i Q)K_i^*$, together with $\HS{K_i(\tr_i Q)K_i^*}\le\HS{\tr_i Q}$, gives
\[
 \HS{\tr_i X}^2\le \HS{\tr_i P}\HS{\tr_i Q}
 \le \tfrac12\big(\HS{\tr_i P}^2+\HS{\tr_i Q}^2\big).
\]
The two positive matrices have the same singular values as $X$. Apply monotonicity and convexity to the last bound and average the positive cases for $P$ and $Q$. This proves the step for every $X$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The pure-state assertion follows by vectorization as explained after \eqref{matrix}. For any ensemble giving $\rho$, the fractions average to $F_i$. Applying convexity and then taking the infimum of ensemble costs proves \eqref{marg}.

For the matching upper bound, average a pure pair under $U\otimes\overline U$ with Haar-distributed $U$. This preserves the fraction and gives $\sigma_{d,F}$, by the decomposition of the conjugation representation on matrices into scalars and traceless matrices \cite{tv}. The average is a convex combination of local unitary images, and a finite ensemble suffices by compactness and Carathéodory's theorem. For $F\le1/d$ choose a product vector with squared overlap $F$, for instance $\ket1\otimes(\sqrt{dF}\ket1+\sqrt{1-dF}\ket2)$. On $[1/d,p_*]$ take the diagonal coefficient matrix in \eqref{param} proportional to $(1,r,\ldots,r)$. It has entropy $R_d(F)$ at the specified fraction. For the final linear segment mix the two endpoint ensembles. Products of the resulting ensembles give precisely the right side of \eqref{marg}.
\end{proof}

As a numerical illustration, a qutrit isotropic pair of fraction $8/9$ uses $\log_2 3-1/3$ ebits per pair. At this fraction the diagonal attaining the bound is proportional to $(1,1/2,1/2)$. For a second pair of dimension five and fraction $4/5$ the cost adds $\log_2 5-2/3$ ebits. The sum $\log_2 15-1$ remains a lower bound even if one allows all correlations between the two pairs while fixing just those two overlaps.

\section*{Acknowledgment}
I set the goal of resolving a substantive problem in mathematical physics and requested that new results be compared with the latest preprints. Astra, an AI assistant from OpenAI, selected the problem, derived the determinant and entropy inequalities, found the use of complex flag manifolds to choose bases, assembled the proof, checked related work, and wrote the manuscript and the accompanying tests. The sharp two-factor result of Wang and the cubic-norm bound of Fang helped delineate the many-factor question. The checks test finite matrix instances, constants and scalar formulas. The proof for arbitrary dimensions and numbers of pairs is analytical. The model belonged to the GPT-6 family.

\end{document}